\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{182F40}
\definecolor{teal}{HTML}{026962}
\definecolor{slate}{HTML}{4A6170}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal]{hyperref}
\hypersetup{pdftitle={The typical width of n-queens solutions},
 pdfsubject={Combinatorics of ordinary n-queens solutions},
 pdfauthor={Queens Lab (project contributor Gabriel Arellano)}}
\newcommand{\Prb}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\iid}{\mathrm{iid}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\color{ink}
{\noindent\sffamily\bfseries\fontsize{23}{28}\selectfont
The typical width of $n$-queens solutions\par}
\medskip
\noindent{\sffamily Gabriel Arellano\enspace$\cdot$\enspace Project contributor\enspace$\cdot$\enspace
\href{https://orcid.org/0000-0003-3990-5344}{ORCID 0000-0003-3990-5344}}\par
\noindent{\small\sffamily\color{slate}Mathematical arguments and text generated by OpenAI systems. See \hyperref[credits]{contributions and verification}.}
\medskip

\noindent\textbf{Abstract.}
Mikhailovskii represents a solution by intervals on which the odd and
even arguments separately follow affine rules modulo $n+1$.
For a uniform solution on the ordinary board, we argue that the minimum
number of intervals, divided by $n$, tends in probability to $1/4$ on
even boards and $4/11$ on odd boards. Both limits hold simultaneously
in all eight orientations, with exponentially small probabilities of
fixed deviations. The odd case uses an entropy bound for solutions
confined to sets of cells of asymptotically uniform spatial density.
We also disprove Mikhailovskii's Conjecture~3.4 and show that the
smallest counterexample has order $11$. The finite proof is formalized in Lean. The limit laws remain paper arguments.

\section{The representation and its typical size}
A solution is a permutation $f$ of $[n]=\{1,\ldots,n\}$ for which
the two lists $f(i)+i$ and $f(i)-i$ each have distinct entries as
integers. Write $\mathcal Q_n$ for these solutions and $Q_n=|\mathcal Q_n|$.
For $n\ge4$, choose $F_n$ uniformly from $\mathcal Q_n$. Each distinct
permutation has mass $1/Q_n$, including distinct images under symmetries.

Following \cite[Definitions 1.3--1.5]{M}, partition $[n]$ into nonempty
consecutive intervals. For each interval and each parity of $i$, choose
a separate pair of integers
\begin{equation}\label{eq:affine}
 1\le a\le n,\qquad 0\le b\le n,\qquad f(i)\equiv ai+b\pmod{n+1}.
\end{equation}
The argument is the original index $i$. There is no coprimality
condition on $a$. A residue zero cannot encode an actual value.
The source assigns width to a representation. Write $w(f)$ for its
minimum over all representations and $W(f)=\min_{\sigma\in D_4} w(\sigma f)$,
where the square symmetries act on the graph of $f$. Put
$w_n=w(F_n)$ and $W_n=W(F_n)$.

\begin{theorem}\label{th:main}
Let $c_n=1/4$ for even $n$ and $c_n=4/11$ for odd $n$.
For each $\eps>0$ there is $b_\eps>0$ such that, for all sufficiently large $n$,
\[
 \Prb\left(\max_{\sigma\in D_4}
     \left|w(\sigma F_n)/n-c_n\right|>\eps\right)\le e^{-b_\eps n}.
\]
Thus $w_n/n-c_n$ and $W_n/n-c_n$ tend to zero in probability
and in $L^p$ for every fixed $1\le p<\infty$.
\end{theorem}

\noindent
Mikhailovskii's Width Theorem gives \emph{one} solution of width at
most three for every $n>3$. His Conjecture~3.4 asks for a
representative of width at most four in \emph{every} orbit at certain orders. The next
section settles this second question. Theorem~\ref{th:main} treats
all orders, regardless of the conjecture's arithmetic hypotheses.

\medskip
\noindent\textbf{Why the two constants differ.}
On an even board any four consecutive arguments fit a single piece.
On an odd board, values two positions apart must agree in parity
to share a piece. With independent fair parities the longest usable
prefix of length at most four has mean $11/4$. Two issues remain.
Longer pieces might save a linear number of cuts, and the parities of
legal solutions are dependent. Section~4 rules out the first effect.
Sections~5 and~6 transfer an exponential tail bound from independent
bits to the actual law of the parities. All logarithms are natural.

\newpage
\section{The first counterexample}\label{sec:first}

Write $R(i)=n+1-i$. Reversing the arguments or reflecting the values
preserves $w$. Either operation preserves intervals up to reversal,
permutes or preserves the parity classes and replaces the slope by
$-a$ modulo $n+1$, still nonzero. Each operation is an involution.
Transposition replaces $f$ by its inverse. Thus
\begin{equation}\label{eq:sym}
 W(f)=\min\{w(f),w(f^{-1})\}.
\end{equation}

\noindent\textbf{Short intervals.}
A singleton in a parity class admits $a=1$ with $b$ chosen by substitution.
An empty class imposes no condition. Two consecutive members of a class
can be fitted precisely when
\begin{equation}\label{eq:pair}
 2a\equiv f(i+2)-f(i)\pmod{n+1}
\end{equation}
is soluble. The difference is nonzero modulo $n+1$ by injectivity,
so a solution automatically gives an allowed slope. For even $n$ this
always works. For odd $n$ it works precisely when the two values have
equal parity. These tests suffice on intervals of length at most four.
Blocks of four for even $n$, or two for odd $n$, with any shorter final
block, give $w\le\lceil n/4\rceil$ or $w\le\lceil n/2\rceil$, respectively.

\noindent\textbf{Composition.}
For solutions $A,B$ of sizes $m,k>1$, their composition at size $mk$
has values $k(A(i)-1)+B(j)$ at $k(i-1)+j$. The generalized version
allows $A=A_j$ to depend on $j$. An order is $Q$-irreducible if no
solution is an ordinary composition of smaller solutions. A fundamental
set meets every orbit \cite[Definitions 2.1--2.2, 3.1 and 3.3]{M}.
Conjecture~3.4 therefore asserts $W(f)\le4$ for every solution when
$n-1,n$ are both $Q$-irreducible.

\begin{proposition}\label{prop:eleven}
The least order violating Conjecture~3.4 is $11$.
\end{proposition}
\begin{proof}
Both $10$ and $11$ are irreducible even for generalized composition.
The former would need a solution of size two and the latter is prime.
Consider the following permutation and its inverse.
\begin{center}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
$i$&1&2&3&4&5&6&7&8&9&10&11\\ \midrule
$f(i)$&\textbf{5}&3&\textbf{8}&6&\textbf{11}&2&\textbf{10}&7&\textbf{9}&4&1\\
$f^{-1}(i)$&\textbf{11}&6&\textbf{2}&10&\textbf{1}&4&\textbf{8}&3&\textbf{9}&7&5\\
\midrule
$f(i)+i$&6&5&11&10&16&8&17&15&18&14&12\\
$f(i)-i$&4&1&5&2&6&$-4$&3&$-1$&0&$-6$&$-10$\\
\bottomrule
\end{tabular}
\end{center}
The last two rows certify legality. In both $f$ and $f^{-1}$ the
five bold entries alternate in parity.
By \eqref{eq:pair}, each successive pair forces a cut in one of the
two intervening gaps. The four gap sets are disjoint. Both rows also
admit lengths $2,2,2,2,3$ since the entries at $9$ and $11$ have
the same parity. Hence all eight widths are five.

The short-interval bounds settle every smaller order except $9$.
At $9$, one admissible triple starting at an odd index suffices, since
pairs fill both sides. If no such triple existed in either $f$ or its inverse, both $f$ and
$f^{-1}$ would alternate in value parity on $1,3,5,7,9$.
The queens with both coordinates odd would use either $\{1,5,9\}$
or $\{3,7\}$ on each axis. Both sets of coordinates have the same size
and step four. Translating each axis and dividing by four would give a
solution of size two or three. Neither exists. At size three the queen
in the middle column leaves at most one possible row for both neighbours.
\end{proof}

\newpage
\section{An exact family and the role of the index}

The computational check through $14$ reported just after Conjecture~3.4 in \cite{M}
disagrees with Proposition~\ref{prop:eleven} under the printed definitions.
We do not know the reason. The following family gives further examples
and separates two possible choices of argument in \eqref{eq:affine}.

\begin{proposition}\label{prop:family}
Let $n$ be odd, $1\le t<n$, $0\le b<n$, and
$\gcd(n,t(t-1)(t+1))=1$. Then
\[
 h_{t,b}(i)=1+\big((t(i-1)+b)\bmod n\big)
\]
is an ordinary solution. Put $(d,c)=(t,b)$ if $2t<n$ and
$(d,c)=(n-t,n-1-b)$ otherwise. Then
\[
 w(h_{t,b})=d+\mathbf1_{\{c\ge d\}} .
\]
The inverse has parameters $t^{-1},-t^{-1}b$ reduced modulo $n$.
\end{proposition}
\begin{proof}
The values and both diagonal lists are injective even modulo $n$.
Reflecting the values if necessary gives $h_{d,c}$ with $2d<n$.
Successive increments are $d$ except for jumps of $d-n$ when the
residue wraps around. Cutting at each wrap works, since between wraps
the values are ordinary affine with slope $d$ and the intercept may
be reduced modulo $n+1$.

Pair the gaps as $(1,2),(3,4),\ldots,(n-2,n-1)$, numbering each by
the index on its left. No pair contains two wraps since $2d<n$.
A pair containing one has net increment $2d-n$, odd, so it forces a
cut. The number of wraps is $\lfloor(c+(n-1)d)/n\rfloor$.
Adding one gives the formula. The inverse follows by solving modulo $n$.
\end{proof}

\noindent\textbf{Order 17.}
The example $h_{5,0}$ has inverse $h_{7,0}$, so four widths are five
and four are seven. Directly, at $i=3,7,10,14$ the step-two increments
are all $-7$ for the first map and $-3$ for its inverse.
Order $17$ is prime. At $16$ the only possible factor sizes are
$4,4$, since size two is impossible. The two order-four solutions
$(2,4,1,3)$ and $(3,1,4,2)$, found by checking the $24$ permutations,
both have difference set $\{-2,-1,1,2\}$. In a generalized composition
choose two $j$'s with $B(j)-j=2,-2$ respectively and then choose
$i$'s with $A_j(i)-i=1,2$ respectively. Both composed differences
are six, a diagonal collision. This proves irreducibility directly.

\noindent\textbf{Large widths.}
For odd $u\ge3$, take $n=u^2+4$ and $t=(n-u)/2$. Then $t^2\equiv-1
\pmod n$, so $t$ is a unit and a common divisor of $n$ and $t\pm1$
divides two. The inverse slope is $-t$. Hence $W(h_{t,0})=t$ and
$W(h_{t,0})/n\to1/2$. This attains the universal odd upper bound
asymptotically along a sequence. We make no irreducibility assumption
or claim for the sequence as a whole. Its first term $u=3$ gives
another counterexample at $13$, since $12$ has no factorization
into two orders of solutions greater than one.

\noindent\textbf{A convention check.}
Replacing $i$ by its rank within a parity class changes the problem.
Under that rule any four consecutive indices work for either parity
of $n$, since two arguments of a class now differ by one.
Even this variant has a counterexample at $17$. For $h=h_{4,10}$,
$h\circ h=R$ by composition modulo $17$, so the inverse is a reflection.
The step-two increments are
\[
 -9,-9,8,8,-9,-9,8,8,8,-9,-9,8,8,-9,-9 .
\]
A length-five piece requires equality of the first and third increments
in its window modulo $18$. Only start $7$ passes. No longer interval
can pass, since it would contain two length-five windows. Four pieces
would require one five and three fours, forcing the five to start at
$1,5,9$ or $13$. This also rules out four pieces in every orientation,
since reversing a rank order preserves affinity. We use \eqref{eq:affine}
throughout the remaining argument.

\newpage
\section{Counting descriptions and removing long pieces}

The following finite counts illustrate the effect of optimizing over
orientations. Entries are counts of permutations. Each row, divided by
the corresponding $Q_n$, gives the indicated probability distribution.
\begin{center}
\begin{tabular}{@{}rlrrrrrr@{}}
\toprule
$n$ & Width & 2 & 3 & 4 & 5 & 6 & $Q_n$\\ \midrule
9 & $w$ & 20 & 80 & 212 & 40 & 0 & 352\\
9 & $W$ & 40 & 160 & 152 & 0 & 0 & 352\\
11 & $w$ & 8 & 96 & 1212 & 1144 & 220 & 2680\\
11 & $W$ & 16 & 192 & 1920 & 552 & 0 & 2680\\
\bottomrule
\end{tabular}
\end{center}
The program \texttt{check\_width.py} enumerates legal permutations.
It checks each width by two methods, direct interpolation tables with
dynamic programming and a greedy scan using modular differences.
The proofs require no numerical extrapolation.

\subsection*{A counting bound}
For $1\le r\le n$, encoding an orientation, a subset of the $n-1$ gaps,
and two parameter pairs per piece gives
\begin{equation}\label{eq:count}
 |\{f\in\mathcal Q_n:W(f)\le r\}|
 \le8\sum_{j=1}^r\binom{n-1}{j-1}[n(n+1)]^{2j}
 \le8\cdot2^{n-1}[n(n+1)]^{2r}.
\end{equation}
Invalid and redundant descriptions only enlarge the bound.
Simkin's Theorem~1.1 \cite{S} gives $\log Q_n=n\log n-\alpha n+o(n)$.
Taking $r=\lfloor(1/4-\eps)n\rfloor$ with fixed $0<\eps<1/4$,
the log of the last bound is at most $(1-4\eps)n\log n+O(n)$.
Thus
\begin{equation}\label{eq:even}
 \Prb\{W_n\le(1/4-\eps)n\}
 \le\exp\{-4\eps n\log n+O(n)\}.
\end{equation}
Together with the deterministic bound for even $n$, this proves the
even part of Theorem~\ref{th:main} simultaneously for all orientations.

\subsection*{Long pieces are negligible}
Let $C(f)$ denote the minimum with every piece limited to length four.
Let $T(f)$ count the indices $1\le i\le n-4$ for which
\begin{equation}\label{eq:triple}
 f(i+4)\equiv 2f(i+2)-f(i)\pmod{n+1}.
\end{equation}
A piece of length $\ell>4$ forces $\ell-4$ such equalities, and
splitting off its last $\ell-4$ positions as singletons works. Thus
\[
 0\le C(f)-w(f)\le T(f),\qquad
 \Prb\{T(F_n)\ge s\}\le\binom{n-4}{s}n^{n-s}/Q_n
 \quad(1\le s\le n-4).
\]
Indeed, choose $s$ starts and record all values except their $s$ distinct
right endpoints. Fill the missing entries in increasing order using
\eqref{eq:triple}. Each has at most one possible value, even for
overlapping windows. For $s=\lceil\delta n\rceil$, $0<\delta<1$ fixed,
this gives $\exp\{-\delta n\log n+O(n)\}$ as an upper bound.

\newpage

\section{Counting solutions on restricted boards}\label{sec:mask}

The next estimate supplies the only information about the random placement
needed beyond the total count. Write $S=[-1/2,1/2]^2$, $I=[-1,1]$,
and let $U,V$ be the uniform probability measures on $S,I$, respectively.
Put $x_i=(i-(n+1)/2)/n$ and $z_{ij}=(x_i,x_j)$.
All measure limits below are weak.

\begin{theorem}[Restriction bound]\label{th:mask}
Let $A_n\subseteq[n]^2$ be deterministic sets of allowed cells such that
\begin{equation}\label{eq:mask}
 \frac1{n^2}\sum_{(i,j)\in A_n}\delta_{z_{ij}}\ \longrightarrow\ \rho U,
 \qquad 0<\rho\le1 .
\end{equation}
For a uniform ordinary solution $F_n$,
\[
 \limsup_{n\to\infty}\frac1n
 \log\Prb\bigl((i,F_n(i))\in A_n\text{ for all }i\bigr)\le\log\rho ,
\]
where $\log 0=-\infty$.
\end{theorem}

\noindent
For example, choosing either the even or the odd columns separately in
each row gives $\rho=1/2$. Indeed, pair adjacent columns. For a continuous
test function the discrepancy from half the full sum, after division by
$n^2$, is bounded by its modulus of continuity at $1/n$ plus $O(1/n)$.
The estimate is uniform over the row choices. Selecting a most probable
word at each $n$ therefore gives
\begin{equation}\label{eq:word}
 \max_{u\in\{0,1\}^n}\Prb\bigl((F_n(i)\bmod 2)_{i=1}^n=u\bigr)
 \le 2^{-n}\exp(o(n)).
\end{equation}
This maximum is at least $2^{-n}$ by averaging. A matching lower
bound for \emph{each} word would be false. In fact, a permutation uses exactly $\lceil n/2\rceil$ odd
values. Independent bits meet that condition with probability
$2^{-n}\binom n{\lceil n/2\rceil}=O(n^{-1/2})$. The two laws thus
have total variation distance tending to one.

\subsection*{The variational input}
For a probability $\mu$ on $S$, write $\mu_+$ and $\mu_-$ for its images
under $x+y$ and $y-x$. A step queenon has constant density on cells of
a regular square grid, uniform coordinate marginals and both diagonal
projections bounded above by Lebesgue measure $\lambda$ on $I$.
Let $\Gamma$ be the weak closure of this class. For $\mu\in\Gamma$,
$\nu_\pm=\lambda-\mu_\pm$ are probability measures since $\lambda(I)=2$.
Writing $D(P\Vert R)=\int\log(dP/dR)\,dP$ for relative entropy (infinite if $P\not\ll R$), Simkin's formula is
\begin{align}
 \mathcal H_q(\mu)
 &= 2\log 2-3-D(\mu\Vert U)-\sum_{\sigma=\pm}D(\nu_\sigma\Vert V),
 \label{eq:sim}\\
 \lim_{n\to\infty}\frac{\log Q_n-n\log n}{n}
 &=\max_{\mu\in\Gamma}\mathcal H_q(\mu)=-\alpha .\notag
\end{align}
See \cite[Definitions 2.4, 2.8 and 2.9, Lemma 2.22, Theorem 2.24
with $\Delta=\Gamma$]{S}. Weak convergence alone cannot detect
a choice of column parities. We retain the restriction in a finite
entropy estimate before passing to the limit.

\newpage
\subsection*{Random exposure with weights}
\begin{proof}[Proof of Theorem~\ref{th:mask}]
Let $B_n$ be the family of solutions contained in $A_n$. Pass to a
subsequence realizing the limsup with $B_n\ne\varnothing$,
unless the conclusion is immediate. Under the uniform law on $B_n$ let
$\mu_n$ be the expected empirical probability measure of the $n$ queen
centres. Pass to a further subsequence with $\mu_n\to\mu$ by compactness.

Then $\mu\in\Gamma$. Spreading each point uniformly on its cell gives,
for each solution, a step queenon \cite[Observation 2.5]{S}. Indeed, in
each direction the projected density linearly interpolates the zero-one
diagonal occupancies on the $1/n$ grid, with zero at the two ends.
Averaging preserves the step conditions on this common grid. The spreading
moves points by $O(1/n)$, so the weak limit is unchanged.

Place a marker on each unused diagonal. In each direction there are
$m=n-1$ markers on the $2n-1$ lines at coordinates $d/n$, $|d|<n$.
Their expected empirical probability measures satisfy
\[
 \nu_{n,\sigma}=
 \frac1m\bigg(\sum_{|d|<n}\delta_{d/n}-n(\mu_n)_\sigma\bigg)
 \longrightarrow\lambda-\mu_\sigma=\nu_\sigma .
\]
Label the queens and the two marker families independently and uniformly
within each type. The vector $Y$ of all labelled locations has entropy
\begin{equation}\label{eq:label}
 H(Y)=\log|B_n|+\log n!+2\log m! .
\end{equation}
Each line now belongs to exactly one object. This use of markers follows
\cite[Section 4]{A}. For related random-order arguments see
\cite[proof of Theorem 3.1]{L} and \cite[Section 4]{S}.

Fix continuous $\phi$ on $S$ and $\psi_\sigma$ on $I$, normalized by
$\int e^\phi\,dU=\int e^{\psi_\sigma}\,dV=1$ for each sign. Give a queen
and a marker of sign $\sigma$ the respective location weights
\[
 b_{ij}=\frac{\mathbf1_{\{(i,j)\in A_n\}}e^{\phi(z_{ij})}}{\rho n^2},
 \qquad b^\sigma_d=\frac{e^{\psi_\sigma(d/n)}}{2n}.
\]
Each type has total weight $1+o(1)$ by \eqref{eq:mask} and Riemann sums.
The largest individual weights are $O(n^{-2})$ and $O(n^{-1})$.

Give the objects independent uniform priorities in $[0,1]$, independent
of $Y$, and expose in decreasing order. For fixed priorities and history,
let $Z$ be the sum of weights of locations for the current object using
no previously claimed line. The conditional law $p$ of the current location is supported
on these locations, with positive weight at every possible choice. Hence
\[
 H(p)+\sum_{a:p_a>0} p_a\log b_a\le\log Z
\]
by comparison with weights normalized by $Z$, using $b$ for either type.
Averaging and applying the chain rule, since the priorities are independent of $Y$, gives
\begin{equation}\label{eq:gibbs}
 H(Y)+\E\sum_{\text{objects}}\log b_{\rm chosen}
 \le \sum_{\text{objects}}\E\log Z .
\end{equation}

\newpage
\noindent
\textbf{Available weight.} To bound the right side of \eqref{eq:gibbs}, fix the full assignment and the current
priority $x$, averaging only over the other priorities. For a queen,
exclude cells on its own four lines and all cells occupied in the
assignment. These $O(n)$ cells have total weight $O(1/n)$.
Every other cell has four distinct owners, all different from the
current queen. Indeed a marker owns one line, and two distinct cells
share at most one line. The cell remains available precisely when all
four owners have smaller priorities, with probability $x^4$. For a
marker only its own line is exceptional, and every other candidate
line survives with probability $x$.

Consequently Jensen's inequality bounds $\E\log Z$ for a single
object from above by
\[
 \int_0^1\log\big((1+o(1))x^k+C/n\big)\,dx=-k+o(1),
 \qquad k=4\ \text{or}\ 1 .
\]
Here the errors are uniform in the assignment for fixed tests. The
integrand lies between $k\log x-O(1)$ and a constant for large $n$.
The sum of these upper bounds is $-4n-2m+o(n)$. On the other hand
the expected log weight of the assignment is exactly
\begin{align*}
 &-n\log(\rho n^2)-2m\log(2n)\\
 &\hspace{12mm}{}+n\int\phi\,d\mu_n
      +m\sum_{\sigma=\pm}\int\psi_\sigma\,d\nu_{n,\sigma}.
\end{align*}
In \eqref{eq:label}, Stirling's formula yields
$\log n!+2\log m!=3n\log n-3n+o(n)$. Substituting in
\eqref{eq:gibbs}, dividing by $n$ and taking the limit superior gives
\begin{equation}\label{eq:dual}
 \limsup\frac{\log|B_n|-n\log n}{n}
 \le \log\rho+2\log2-3
    -\int\phi\,d\mu-\sum_{\sigma=\pm}\int\psi_\sigma\,d\nu_\sigma
\end{equation}
along the chosen subsequence.

\medskip
\noindent\textbf{Optimizing the weights.} For completeness, on either compact space,
\[
 D(P\Vert R)=\sup\left\{\int h\,dP:
       h\text{ continuous},\ \int e^h\,dR=1\right\}.
\]
Subtracting $\log\int e^h\,dR$ normalizes any test. The upper bound
follows from nonnegativity of relative entropy against the tilted law.
For the converse, it suffices to construct bounded measurable tests since they can be
approximated in $L^1(P+R)$ by continuous tests with the same bound,
by regularity. If $P\ll R$, truncate $\log(dP/dR)$ to $[-M,M]$.
Its negative part is $P$-integrable and the exponentials are dominated
by $1+dP/dR$, so the normalized integrals tend to $D(P\Vert R)$,
possibly infinite. Otherwise use $M$ times the indicator of an
$R$-null set of positive $P$-mass.

Optimize the three tests independently in \eqref{eq:dual}. The right
side becomes $\log\rho+\mathcal H_q(\mu)\le\log\rho-\alpha$.
Subtracting the full count in \eqref{eq:sim} proves the assertion.
\end{proof}
\newpage
\section{Odd boards and the constant \texorpdfstring{$4/11$}{4/11}}

For odd $n$, put $X_i=f(i)\bmod 2$. By \eqref{eq:pair}, $C(f)$ is a
function $K(X)$ of this word alone. It counts the fewest pieces of
length at most four on which symbols at distance two agree.

\begin{lemma}\label{lem:bits}
For independent fair bits $X_1,\ldots,X_n$ and every $\eps>0$,
\[
 \Prb_{\iid}(|K(X)/n-4/11|>\eps)\le e^{-a_\eps n}
\]
for some $a_\eps>0$ and all sufficiently large $n$.
\end{lemma}
\begin{proof}
Taking the longest admissible prefix is optimal. In any optimal
partition this prefix covers at least the first piece. Deleting the
prefix leaves at most the old number of pieces minus one, because
truncating a piece preserves admissibility. Induct on the remaining
length. This argument also applies without a length cap.

Extend to an infinite fair word and put $D_i=X_i\mathbin{\oplus}X_{i+2}$
with $\oplus$ addition modulo two. For each $m\ge3$ the map
\[
 (X_1,\ldots,X_m)\longleftrightarrow(X_1,X_2,D_1,\ldots,D_{m-2})
\]
is bijective by successive reconstruction. Thus the $D_i$ are
independent fair bits. A greedy piece starting at $i$ has length
\[
 L=\begin{cases}
 2 & D_i=1,\\
 3 & D_i=0,\ D_{i+1}=1,\\
 4 & D_i=D_{i+1}=0 .
 \end{cases}
\]
The next start is at least $i+2$, beyond both inspected positions.
Conditionally on the previous starts and tests, its two comparisons
are fresh independent bits. The successive lengths are therefore
independent with probabilities $1/2,1/4,1/4$ and mean $11/4$.

Writing $S_j=L_1+\cdots+L_j$, we have
$K(X)=\min\{j:S_j\ge n\}$ by truncating the last piece.
For $0<\eps<4/11$ put $j_\pm=\lfloor(4/11\pm\eps)n\rfloor$.
The two tail events imply $S_{j_-}\ge n$ or $S_{j_+}<n$,
respectively. These are linear deviations from the means. For either
sign, the exponential Markov bound with sufficiently small fixed
$t>0$ gives exponential decay, since
$\log\E e^{\pm t(L-11/4)}=O(t^2)$. Larger tolerances follow by inclusion.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
Write $X(F_n)$ for the parity word of the solution. Summing
\eqref{eq:word} over any set $E_n$ of binary words gives
\[
 \Prb(X(F_n)\in E_n)\le |E_n|2^{-n}\exp(o(n))
 = \Prb_{\iid}(X\in E_n)\exp(o(n)).
\]
Apply
Lemma~\ref{lem:bits} at tolerance $\eps/2$ and use the estimate for
$T$ at the same tolerance (reducing $\eps$ first if necessary).
This proves exponential concentration for $w_n/n$ on odd boards.
Each symmetry preserves the uniform law, so a union bound over the eight
maps suffices. The minimum satisfies the same conclusion. Boundedness
gives the claimed $L^p$ convergence.
\end{proof}

\medskip
\noindent\textbf{Consequences.} In either parity, $\E w_n=c_n n+o(n)$ and $\E W_n=c_n n+o(n)$, with
both variances $o(n^2)$. The arithmetic of $n+1$ beyond its parity
does not affect these leading constants. Determining the scale of the
fluctuations or of the saving $w_n-W_n$ requires more information.

The results concern the number of pieces in \eqref{eq:affine}.
They give no general algorithmic lower bound or conclusion about
$\mathsf P$ versus $\mathsf{NP}$.

\newpage
\section{Relation to row and column information}
The list theorem of \cite{A} offers a shortcut.
Set $k=n$, let row $i$ report $j\bmod2$ for a queen at $(i,j)$, and
let every column give the same constant report. The axes are fixed.
The period-two row rule and the period-one column rule give
$h=\log 2+o(1)$ by Corollary~2 there. By Corollary~1, lists of at most
$\exp((\log 2-\eta)n)$ words have exponentially small probability for
any fixed $\eta>0$. Lemma~\ref{lem:bits} gives such a list of
exceptional words with $\eta=a_\eps$. This suffices for the odd limit.

The pointwise bound \eqref{eq:word} is stronger than the list conclusion
alone. It can also be recovered from the proof in \cite{A}. In its
Lemma~3 retain the original cell weights only on cells matching a
prescribed word, leaving the marker weights unchanged. On the restricted
family this gives $L=0$ in that lemma. Its total cell weight is
$T=1/2+o(1)$ uniformly, by the mean discrepancy bound in Section~8
there. Proposition~4 at $k=n$ then gives \eqref{eq:word}.
Theorem~\ref{th:mask} covers arbitrary restrictions satisfying
\eqref{eq:mask} and its proof uses no result of \cite{A} as a premise.

\subsection*{Contributions, AI use and verification}\phantomsection\label{credits}
\begingroup\small
\noindent\textbf{Project background.}
Gabriel Arellano's early work on random placements allowed repeated
draws of a square and counted coincidences as failures. Here we sample
uniformly from complete legal placements. A more direct link comes
from his questions about
\href{https://github.com/peterallenwebb/pnqueens/tree/c08604b11509720f0cbb64d7e554c645127f8284}{Peter Allen Webb's computations}.
After the split by square colour was identified, Arellano asked how far
it generalized, including at full occupancy, and what it cost to list
patterns \cite{A}. In a known row $i$, the colour $(i+j)\bmod 2$
determines the column parity $j\bmod 2$ and conversely.

\textbf{This question.}
Arellano selected Mikhailovskii's paper \cite{M} and directed the
investigation. He requested a probabilistic generalization, separate
treatment of odd orders and a test of whether \cite{A} could supply
the required parity estimates. OpenAI systems in the earlier project
discussion proposed the order-$17$ witness with slope five, the parity
obstruction, the description count, the even limit and the fair-bit
prediction $4/11$.

\textbf{Development and checks.}
OpenAI systems found the order-$11$ witness, proved minimality, derived
the affine family formula and developed the restriction bound and
odd-order proof. The argument uses Simkin's enumeration and variational
formula \cite{S} and adapts the unused-diagonal markers of \cite{A}.
OpenAI systems wrote the paper, programs and Lean source, ran the tests
and reviewed the arguments. Lean checks the eight widths and the refutation.
The new \texttt{WidthMinimum.leastFailure} uses \texttt{Width11.counterexample}
and proves minimality, including the inverse argument at nine.
The family formula and limit laws remain outside Lean. No human proof review is recorded.\par
\endgroup

\end{document}